\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={An oscillating prefactor for eigenvalues of model-space Gram matrices}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\F}{\mathcal F}\newcommand{\LL}{\mathcal L}

\newcommand{\ii}{\mathrm i}
\allowdisplaybreaks
\title{An oscillating prefactor for eigenvalues of model-space Gram matrices}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}\maketitle
\begin{abstract}
We study $M_{ij}=(1-\Theta(x_i)\Theta(x_j))/(n(x_i+x_j))$ on the $n$ equal-cell midpoints of $[1,2]$, with $5\mid n$ and a half-plane Blaschke product $\Theta$ having $n/5$ and $2n/5$ equally spaced midpoint zeros in $[0.3,0.6]$ and $[3,5]$, respectively. For bounded $s=k-(n+1)/2$ we obtain $\log\lambda_k(M)=\log(2\pi)-nS-2as+f(nh_*+ps)+o(1)$ with a periodic correction given by a theta series. For $n=10j+5$, the sequence $e^{nS}\lambda_{(n+1)/2}(M)$ has a limit point on each side of $2\pi$. Its geometric means tend to $2\pi$. 
\end{abstract}

\section{A central eigenvalue}
When does the prefactor of an exponentially small eigenvalue settle to a constant? We study this question in the reproducing kernel of a finite-dimensional model space. Take distinct $x_i>0$, weights $w_i>0$ and positive zeros $\mu_l$, counted with multiplicity. Set
\begin{equation}\label{M}
 \Theta(w)=\prod_{l=1}^N\frac{\mu_l-w}{\mu_l+w},\quad
 C_{ij}=\frac{\sqrt{w_iw_j}}{x_i+x_j},\qquad
 M_{ij}=C_{ij}(1-\Theta(x_i)\Theta(x_j)).
\end{equation}
Number eigenvalues in decreasing order from one. In our example $5\mid n$, $x_i=1+(i+1/2)/n$ for $0\le i<n$, $w_i=1/n$. Take the midpoints of $n/5$ equal cells in $[0.3,0.6]$ and $2n/5$ equal cells in $[3,5]$ as zeros. Thus $N=3n/5$.

\begin{theorem}\label{main}
For these data there are $S>0$, $0<h_*<1/10$, $a>0$, $-1<p<0$ and a continuous odd one-periodic function $f$, strictly positive on $(0,1/2)$, such that, uniformly for bounded $s=k-(n+1)/2$,
\begin{equation}\label{result}
 \log\lambda_k(M)=\log(2\pi)-nS-2as+f(nh_*+ps)+o(1).
\end{equation}
For $n=10j+5$, the sequence $e^{nS}\lambda_{(n+1)/2}(M)$ has a limit point on each side of $2\pi$. Its geometric means tend to $2\pi$.
\end{theorem}

Here is a prescription for the constants. With $\gamma=dx$ on $[1,2]$ and $\kappa$ uniform on the two zero intervals with respective masses $1/5,2/5$, put
\[
 P_x(dt)=\frac{x\,dt}{\pi(x^2+t^2)},\qquad P\sigma=\int P_x\,d\sigma(x).
\]
The second measure is placed at $\ii t$. Write $I(\rho)=\iint-\log|z-w|\,d\rho(z)d\rho(w)$ and $U^\rho$ for its potential. Let $\F(Q,h)$ minimize $I(\sigma-\eta)$ under
\begin{equation}\label{charges}
 0\le\sigma\le\gamma,\quad 0\le\eta\le P\kappa,\quad
 |\sigma|=|\eta|=Q,\quad (P\kappa-\eta)([-1,1])=h .
\end{equation}
Write $F(Q)=\min_h\F(Q,h)$, $h_*(Q)$ for the minimizing mass. At $q=1/2$, set
\[
 h_*=h_*(q),\quad S=F'(q),\quad a=a_q=F''(q)/2,\quad
 c=c_h=\F_{hh}(q,h_*)/2,\qquad p=h_*'(q).
\]
With $\theta_c(u)=\sum_{l\in\Z}e^{-c(l-u)^2}$, the correction $f(u)$ is the root $x$ of
\begin{equation}\label{theta}
 \sum_{j\in\Z}(-1)^j e^{-a r_j^2-x r_j}\theta_c(u+p r_j)=0,
 \qquad r_j=j+1/2,
\end{equation}
selected by the explicit annulus in Section~\ref{root}. The selection matters because the series also describes neighbouring eigenvalues.

\paragraph{Electrostatic interpretation.}
The three free bands act as conductors. A unit charge on the interval induces fractions $-p$ and $1+p$ of the compensating charge on the two connected arcs. The inverse capacitance in this experiment is $a$. In a second experiment we transfer one unit between the arcs with the interval floating at zero net charge. The inverse capacitance is then $c$. Proposition~\ref{elastance} explains why both experiments use the unperturbed bands even though their endpoints move with the masses.

\paragraph{Strategy of the proof.}
A Clark basis gives a second grid. In a large minor, most grid points near the boundaries are selected. Passing to the omitted points, called holes, puts all three supports strictly inside their integration domains. We prove that the holes on the circle occupy exactly two arcs. An integer can move between these arcs, and summing over this integer produces a theta factor in the elementary symmetric polynomials. A positive column rescaling moves the phase while retaining a spectral gap. This lets us identify one zero of the generating function for every phase, including phases which the original sequence might never visit.

\paragraph{Organization.}
Section 2 gives a general rate and threshold criterion. Sections 3--5 verify the band geometry, pass to integrals and determine their normalization. Section 6 computes the curvature by electrostatics and sums the sectors. Sections 7 and 8 select the eigenvalue and prove strict oscillation. Section 9 gives numerical checks.

\paragraph{Related work.}
Clark's construction \cite{Clark} and displacement estimates for structured matrices \cite{BT} supply the finite-dimensional background. In weighted Cauchy problems \cite{C} the absolute normalization can be found by passing to complementary minors. A second constrained charge also occurs for Fourier sampling \cite{Fourier}. For equal zeros the kernel in \eqref{M} reduces after a change of coordinate to a sampled exponential Gram kernel. Theta factors in multi-cut partition functions are classical in random matrix theory, see Borot and Guionnet \cite[Section 1]{BG}. We use the fixed-filling results of Borot, Guionnet and Kozlowski \cite{BGK} for analytic interactions. The issue here is the transfer of a filling fluctuation to a \emph{single ordered eigenvalue} and the proof that it persists along an explicit sequence.

\section{The two grids and the exponential rate}
We first derive a positive expansion and its limiting energy. This part allows arbitrary positive zeros in a fixed compact subinterval of $(0,\infty)$.

\begin{theorem}\label{rate}
Let $x_i$ be images of the midpoints of $n$ equal cells under a fixed increasing bi-Lipschitz map onto a positive compact interval, with image measure $\gamma$ of Lebesgue measure. Suppose $\max_i|\log w_i|=o(n)$ and $n^{-1}\sum_l\delta_{\mu_l}\to\kappa$ weakly, $|\kappa|=\nu>0$, with all zeros in the compact set above. Define $F$ by omitting the last condition in \eqref{charges}. Then $F$ is continuously differentiable for $0<Q<\min(1,\nu)$ and
\[
 -n^{-1}\log\lambda_k(M)\longrightarrow F'(Q)\qquad(k/n\to Q).
\]
Let $\sigma_Q$ minimize $E(\sigma)=\iint\log((x+y)/|x-y|)\,d\sigma(x)d\sigma(y)$ under the first mass and capacity constraints, and $F_C(Q)=E(\sigma_Q)$. Then $F'(Q)\ge F_C'(Q)$, with equality precisely when $P\sigma_Q\le P\kappa$.
\end{theorem}
\begin{proof}
Put $B(z)=\prod_l(a_l-z)/(1-a_lz)$ with $a_l=(\mu_l-1)/(\mu_l+1)$. We use the Cayley map $z=(w-1)/(w+1)$ and carry the measures with it whenever working in the disk. The energy of a neutral charge is unchanged since the additional logarithms are one-body terms. On the compact plates the capacity densities are bounded and positive. Weak compactness and strict positivity of logarithmic energy on nonzero neutral differences give existence and uniqueness. We use the Dirichlet identity $2\pi I(\rho)=\int|\nabla U^\rho|^2$ for neutral charges of finite energy, obtained by regularization and Green's formula.

Let $\Theta(\ii t_j)=\ii$, $u_j=(\ii t_j-1)/(\ii t_j+1)$. There are $N$ such points by the phase winding and none at infinity. The kernel $(1-\Theta(w)\overline{\Theta(v)})/(w+\bar v)$ has rank at most $N$ by telescoping the product. On these boundary points it is diagonal with positive entries $\sum_l2\mu_l/(\mu_l^2+t_j^2)$. The Schur complement therefore vanishes. In disk coordinates $M=AA^*$, where, up to column phases,
\[
 A_{ij}=\frac{\sqrt{d_i}(1+\ii B(z_i))}{\sqrt{v_j}(z_i-u_j)},\quad
 d_i=w_i(1-z_i)^2/2,\quad v_j=\sum_l\frac{1-a_l^2}{|u_j-a_l|^2}.
\]
In particular its rank is $\min(n,N)$. The phase derivative on the circle is comparable to $n$. Counts on arcs differ by $O(1)$ from the integral of this derivative divided by $2\pi$. Thus the second grid, divided in mass by $n$, converges to $P\kappa$.

For sets $X,Y$ let $D(X,Y)$ be the product of the two squared absolute Vandermondes divided by $\prod_{x\in X,y\in Y}|x-y|^2$. By Cauchy--Binet and the Cauchy determinant,
\begin{equation}\label{CB}
 Z_k=e_k(M)=\sum_{|I|=|J|=k}D(I,J)\prod_{z_i\in I}d_i(1+B(z_i)^2)\prod_{u_j\in J}v_j^{-1}.
\end{equation}
The single-point factors have logarithms totalling $o(n^2)$ uniformly. The plates are separated, and on each grid gaps are bounded below by a constant times $1/n$. Pairs at distance below $\delta$ contribute at most $O(n^{-1}\sum_{j\le Cn\delta}\log(Cn/j))$ to normalized energy. This vanishes in successive limits. Every limit of selected measures is admissible and the converse follows by rounding desired counts on a finite partition, clipping at available counts, correcting $o(n)$ points and refining diagonally. Thus $-n^{-2}\log Z_k\to F(Q)$, since the number of terms is at most $2^{n+N}$. The product of the top $k$ eigenvalues differs by a factor between $1$ and $\binom nk$ from $Z_k$ in the appropriate order. Secants of the convex interpolant of minus its logarithm divided by $n^2$ give the result at differentiability points.

Write $U=U^{\sigma-\eta}$ for the minimizing pair. Mass transfers give levels $L_X,L_Y$ with
\[\begin{aligned}
 U&\le L_X\text{ on }\supp\sigma,\quad U\ge L_X\text{ on }\supp(\gamma-\sigma),\\
U&\ge L_Y\text{ on }\supp\eta,\quad U\le L_Y\text{ on }\supp(P\kappa-\eta).
\end{aligned}\]
Each level is unique by continuity and connectedness of its plate. Expanding the quadratic energy gives a supporting line of slope $2(L_X-L_Y)$. Add small amounts on each plate from the unused capacities near a point shared by the two supports, or remove from occupied mass there. At fixed neighbourhood the quadratic cost is $O((\Delta Q)^2)$. Sending $\Delta Q$ to zero before shrinking the neighbourhood proves $F'=2(L_X-L_Y)$. Convexity gives continuity. The analogous Green potential level $L_C$ gives $F_C'=2L_C>0$.

The Poisson mean of $\log|w-\ii t|$ against $P_x$ is $\log|w+x|$ in the right half-plane. Thus
\begin{equation}\label{bal}
 I(\sigma-\eta)=E(\sigma)+I(P\sigma-\eta).
\end{equation}
If $P\sigma_Q$ is feasible, equality of derivatives follows by tangency. Otherwise $\delta=P\sigma-\eta\ne0$ (if zero, the first plate solves the Cauchy equilibrium by its levels). Inside the disk write $U=G\sigma+V$, where $G$ is the disk Green potential and $V$ is $U^\delta$ plus a constant. On $\supp\delta^-\subset\supp\eta$ we have $V\ge L_Y$. Off this set $V$ is superharmonic on the sphere, including infinity. Hence $V\ge L_Y$ everywhere and $V>L_Y$ in the open disk, since constant boundary values would give $I(\delta)=0$.

If $\sigma=\sigma_Q$, use a shared level point on the first plate. Otherwise, assuming $L_X-L_Y\le L_C$ gives $G(\sigma-\sigma_Q)<0$ on $\supp(\sigma-\sigma_Q)^+$ by the level inequalities. Subharmonicity elsewhere implies nonpositivity throughout the disk. Yet the mean on every concentric circle enclosing the interval is zero by equality of masses. Harmonic continuation from the outer annulus and continuity give a contradiction.
\end{proof}
\section{Why there are three bands}\label{geometry}
We verify the regularity required later for the explicit data of Theorem~\ref{main}. We work at $q=1/2$ in the original half-plane. Write $\alpha=dx-\sigma$ on $[1,2]$ and $\xi=P\kappa-\eta$ on the axis. Reflection symmetry follows from uniqueness.

\begin{proposition}\label{geo}
The holes $\alpha$ occupy one closed interval interior to $[1,2]$. The support of $\xi$ is $|t|\le b_0$ and $|t|\ge b_1$, including infinity, with
\[
 1/2000<b_0<0.95,\qquad 1.5<b_1<40.
\]
In disk length coordinates all three densities are square roots of the products of the distances to the endpoints times strictly positive analytic functions. There are no other level contacts. Hole densities are uniformly below the capacity densities in ratio.
\end{proposition}

\subsection{Slack in the two capacities}
We first show that particles persist even where holes occur. On a gap in $\supp\sigma$, the function $U(e^\ell)$ is strictly convex in $\ell$, by differentiating $-\log|e^\ell-x|$ and $\frac12\log(e^{2\ell}+t^2)$. To the left of the support it increases and to the right it decreases, by equality of the masses. The level inequalities exclude all gaps, including at the ends. Thus $U(x)\le L_X$ for all $x>0$.

On $-1<\ell<\log2+1$, $0<y<\pi/4$, the harmonic function $L_X-U(e^{\ell+\ii y})$ is nonnegative. Rotation increases distance to each positive source, and $|e^{2\ell+2\ii y}+t^2|\le e^{2\ell}+t^2$ for the paired axis terms. On the top the minimum is positive. With $\ell_{\rm strip}=2+\log2$, comparison with a small positive multiple of $\sin(\pi(\ell+1)/\ell_{\rm strip})\sinh(\pi y/\ell_{\rm strip})$ gives a lower bound $c_0 y$ above $[0,\log2]$. At a level point which is a Lebesgue point of the particle density the limiting quotient by $y$ is $\pi x\,d\sigma/dx$. Indeed the normal difference is the integral of Poisson averages, horizontal displacement $O(y^2)$ costs $O(y^2|\log y|)$ by bounded density, and the axis term is smooth and even in height. Off the level the density is one almost everywhere. This gives a uniform positive lower bound. At the left endpoint, the change of the singular term on moving inward by $h$ has kernel $\log(v/|v-h|)$ with $v=x-1$. Its contribution for $v>2h$ is at least $c_1 h\log(1/(2h))$ and the rest is bounded below by $-O(h)$. The right endpoint works identically. Neither endpoint is a contact.

On the circle use $V$ from the proof of Theorem~\ref{rate}. It is minimal on $\supp\xi$. For $\delta=P\sigma-\eta=g\,d\theta/(2\pi)$,
\[
 \partial_r V(ru)=(P_r*g)(u)/(2r),\qquad |u|=1,
\]
by the logarithmic Fourier series and zero mass, with $P_r$ the circle Poisson kernel. At almost every level point $g\le0$ by the radial difference quotient. Elsewhere $\eta=P\kappa$. Hence $\xi\le[P\kappa-P\sigma]_+$ in densities and the second capacity has uniform slack as well.

In fact $\pi P\sigma(t)>\pi P\kappa(t)$ for $0.95^2\le y=t^2\le 2.25$, using densities in $dt$. An upper bound for the right side is $0.09/(0.2025+y)+1.2/(9+y)$ by concavity in the first group and monotonicity in the second. Up to $y=2$ compare with $1/(4+y)$: multiplying the bound by $4+y$ gives a function whose maximum is at an endpoint (its derivative changes sign at most once, from minus to plus), both values below one. Above $2$ compare the bound at $2$ with $0.5/3.25$. The strict density gap gives a strictly positive radial derivative near the boundary on smaller neighbourhoods by the displayed formula. Hence there is no contact throughout the stated range.

\subsection{The interval and a moment bound}
On the first plate $U(x)=\int\log|x-v|\,d\alpha(v)-W(x)$, with
\[
 W'(x)=\log((x-1)/(2-x))-\int x/(x^2+t^2)\,d\eta(t),\qquad W''\ge4-1/2.
\]
The potential is strictly concave on every gap, excluding internal gaps and extra contacts. The support is an interior interval $[d_1,d_2]$. The level inequality implies maximality for the hole problem even without the upper bound, by expanding the energy and using positivity on neutral differences. Translating the holes therefore gives $\int W'\,d\alpha=0$, whence
\begin{equation}\label{moment}
 \int\log((x-1)/(2-x))\,d\sigma(x)\ge-1/4
\end{equation}
by $|\alpha||\eta|=1/4$. With $D(x)=(x-d_1)(d_2-x)$ the density is
\[
 \frac{\sqrt{D(x)}}{\pi^2}\int_{d_1}^{d_2}
 \frac{W'(x)-W'(v)}{x-v}\frac{dv}{\sqrt{D(v)}}.
\]
Indeed the Cauchy transform divided by $\sqrt{(z-d_1)(z-d_2)}\sim z$ has jump determined by the sum of its original boundary values $2W'$. Cauchy integration and subtraction of $W'(x)$ give the formula. Bounded density excludes inverse roots at the free ends, also by the square identity below with polynomial one. This proves regularity on the interval.

\subsection{Counting the arcs}
Write $\rho=\kappa-\sigma$ and let $H$ be the image of $\xi$ under $y=t^2$. Both have mass $1/10$. Symmetry and the Poisson identity give
\begin{equation}\label{axis}
 2U(\ii t)=\int\log(y+x^2)\,d\rho(x)-\int\log|y-v|\,dH(v).
\end{equation}
With $r=y/(1+y)$ the terms in $\log(1-r)$ cancel. Up to a constant we have $V_0(r)-\int\log|r-u|\,d\lambda(u)$ for the image $\lambda$ of $H$, with $V_0=\int\log(r+(1-r)x^2)\,d\rho(x)$. This potential takes its minimum on the support. Thus $\lambda$ solves an unconstrained scalar equilibrium at fixed mass.

For $G(z)=\int d\lambda(u)/(z-u)$, $P(z)=z(1-z)$, stationarity under the real and imaginary parts of $h(u)=P(u)/(z-u)$ gives
\[
 2\int hV_0'\,d\lambda=\iint\frac{h(u)-h(v)}{u-v}\,d\lambda(u)d\lambda(v)
 =P(z)G(z)^2+|\lambda|^2.
\]
Thus $P(G-V_0')^2$ extends analytically across $[0,1]$ by the divided difference of $PV_0'$. It is not identically zero since $G$ has a jump. Stieltjes inversion gives finitely many intervals, with at least square-root vanishing at interior endpoints and at worst inverse roots at $0,1$.

Return to $y$. Let $k_0$ count the intervals, and let $d_0,d_\infty$ indicate occupation of $0,\infty$, with $d=d_0+d_\infty$. Over the finite positive endpoints $e$ put
\[
 R(z)=\frac{\prod_e\sqrt{e-z}}{(\sqrt{-z})^{d_0}},\qquad
 F_0(z)=\int\frac{d\rho(x)}{z+x^2}-\int\frac{dH(v)}{z-v}.
\]
The roots are positive on the negative axis. On each occupied interval both functions change sign across the cut. Their quotient extends across the ends by the square identity, since $F_0=(V_0'-G)(z/(1+z))/(1+z)^2$. In particular $F_0=O(z^{-2+d_\infty/2})$ at infinity. Subtracting the Cauchy integral over the negative sources removes their singularities by a divided difference and leaves an entire function vanishing at infinity. Hence
\begin{equation}\label{moment2}
 F_0(z)/R(z)=\int\frac{d\rho(x)}{R(-x^2)(z+x^2)}=O(z^{-k_0-2+d}).
\end{equation}
The signed measure $d\rho/R(-x^2)$ annihilates the first $m=k_0+1-d$ monomials starting at degree zero in $x^2$. Its signs in order are $+,-,+$ on separated sets. If the quotient has $L$ finite nonnegative zeros counted with multiplicity, then $m+L\le2$. Dividing this measure by $\prod_j(x^2+z_j)$ for these zeros gives annihilation up to degree $m+L-1$ by partial fractions. A quadratic with roots in the two separating gaps has strictly positive integral. An additional vanished moment at infinity would raise $m$ by one.

Each inner gap needs a zero by equality of the endpoint levels, so $2k_0-d\le2$. For $k_0=2$ both ends are occupied and the gap has one simple zero. No other zeros or extra vanished moments are possible. This gives positive analytic factors at all four free ends and throughout the arcs, including at $0,\infty$ where the inverse roots in $r$ cancel against the angular Jacobian. The single extremum gives strict inequality throughout the gap.

For $k_0=1,d=0$, the quotient is positive on the positive axis: subtract from $1/(z+x^2)$ its linear interpolant in $x^2$ at two points in the separating gaps. The difference has signs $+,-,+$ by convexity. Thus $F_0>0$ in the left gap, impossible for a function increasing towards its minimum. A single interval occupying both ends is excluded by the gap at $|t|=1$.

\subsection{Excluding a missing arc and bounding the endpoints}
We give quantitative bounds because they will also control the theta series. The three elementary inequalities used here are certified in Appendix~\ref{cert}.
For the inner mass we have
\[
 h_*\le \frac2\pi\int_0^{0.95}
 \left[\frac13\log\frac{0.36+t^2}{0.09+t^2}
 +\frac1{10}\log\frac{25+t^2}{9+t^2}-\frac1{4+t^2}\right]_+dt
 <0.22/\pi .
\]
There must therefore be an outer arc. If its inner endpoint is $b_1$, its mass is at most $2\int x\,d\kappa(x)/(\pi b_1)=3.38/(\pi b_1)$, whence $b_1<40$.

For all $b_1\ge1.5$ we claim
\begin{equation}\label{ineq}
 \int\operatorname{arsinh}(b_1/x)\,d(\sigma-\kappa)(x)<-0.005 .
\end{equation}
For $b_1\ge10$ the left side decreases since $0.5/b_1<0.6/\sqrt{b_1^2+25}$. Otherwise set $g(x)=\operatorname{arsinh}(b_1/x)$ and $g_0=g(1.5)$. By \eqref{moment} and $\sigma\le dx$,
\[
 \int g\,d\sigma\le g_0/2+0.0175+
 \int_1^2[g(x)-g_0+0.07\log((x-1)/(2-x))]_+\,dx .
\]
The integral is below $0.056$ since $-dg/d\log x$ is between $0.6$ and $1$ on this range. Jensen's inequality on each half of each zero interval gives the lower bound $0.1(g(0.375)+g(0.525))+0.2(g(3.5)+g(4.5))$ for $\int g\,d\kappa$. The last comparison is in Appendix~\ref{cert}.

To evaluate the potential at zero, write $\xi_i,\xi_o$ for the two restrictions of $\xi$, allowing $\xi_i=0$. On the outer rays $U$ is zero by the limit at infinity. For $r\ge0$ let $\mathcal K_r$ be the law of $\operatorname{sgn}(v)\sqrt{v^2+b_1^2}$ with $v$ Cauchy of scale $r$, using equal endpoint masses at $r=0$. For $|t|\ge b_1$ its logarithmic mean of $|t-t'|$ is $\frac12\log(t^2-b_1^2+r^2)$ by symmetry and the Poisson integral. Consequently
\[
 \xi_o=\int \mathcal K_{\sqrt{b_1^2+x^2}}\,d\rho(x)
       -\int \mathcal K_{\sqrt{b_1^2-v^2}}\,d\xi_i(v).
\]
Indeed both sides have equal mass and equal logarithmic potentials on the rays by \eqref{axis}. Their difference has energy zero. All scales used are bounded away from zero, so the inverse-root singularities and quadratic tails have finite energy. The logarithmic mean at zero is $\log(b_1+r)$. Hence
\[
 0\le U(0)=\int\operatorname{arsinh}(b_1/x)\,d(\sigma-\kappa)(x)
 +\int\log\frac{b_1+\sqrt{b_1^2-v^2}}{|v|}\,d\xi_i(v).
\]
If $\xi_i$ were supported on $|v|\le1/2000$, the last term would be at most
$2(0.8/\pi)(1+\log160000)/2000<0.005$ by the capacity bound. This contradicts \eqref{ineq}. The inner arc is present and has the required width. This completes the proof of Proposition~\ref{geo}.

\section{From complementary minors to three integrals}\label{quad}
The transformation to holes removes both upper constraints locally. We keep the mesh factors because a constant per particle survives in the eigenvalue.

Let $X,Y$ be the two complete disk grids. Write $P_X(w)=\prod_{z\in X}(w-z)$, $Q_0(w)=\prod_l(1-a_lw)$, and $c_0$ for the absolute leading coefficient of $Q_0(B-\ii)$. A sector of $Z_j$ has $l$ omitted circle nodes with $|t|\le1$. Its three hole counts are
\[
 (m_X,m_0,m_1)=(n-j,l,N-j-l),\qquad \boldsymbol{\tau}=(\tau_X,\tau_0,\tau_1),\qquad \tau_a=m_a/n .
\]
Denote its contribution by $Z_{j,l}$. With $H_X=X\setminus I$, $H_Y=Y\setminus J$, its summand is
\[
 C_n D(H_X,H_Y)\prod_{z_i\in H_X}\frac{Q_0(z_i)^2}{d_i|P_X'(z_i)|^2}
 \prod_{u_j\in H_Y}\frac{|P_X(u_j)/Q_0(u_j)|^2}{v_j}.
\]
Here $C_n$ is $D(X,Y)$ times the two full weight products in \eqref{CB} times $c_0^{2(N-n)}$. Indeed deleting a point divides out its same-plate differences and restores its cross distances. Pairs deleted twice require the factor $D(H_X,H_Y)$. On $X$ use $|B-\ii|^2=1+B^2$, and on $Y$ use $|B'|=v_j$.

Let $(\varepsilon_X,\varepsilon_0,\varepsilon_1)=(1,-1,-1)$ and $\beta=P\kappa$ in disk coordinates. Take three disjoint closed intervals in length coordinates around the bands, with images under unit-speed maps $\psi_a$ inside the three plates (splitting the circle at $|t|=1$). Choose the intervals slightly larger than the supports. Put
\[
 V_a=2\varepsilon_a U^{\gamma-\beta}\circ\psi_a,\quad
 \rho_\zeta=\sum_a \varepsilon_a(\psi_a)_\#\zeta_a,\quad
 \LL(\zeta)=\sum_a\int V_a\,d\zeta_a-I(\rho_\zeta).
\]
All potentials here use disk distances. The undeleted full charge is not neutral. For fixed masses $\boldsymbol{\tau}$ write $\zeta_{\boldsymbol{\tau}}$ for the maximizer without density bounds on these intervals. At the central masses $\boldsymbol{\tau}_*=(1/2,h_*,1/10-h_*)$ it is the hole measure by Proposition~\ref{geo} and the first variation inequalities. We establish just below, independently of quadrature, that regularity, strict exterior gaps and strict density slack persist for nearby masses. In particular
\begin{equation}\label{value}
 \F(j/n,l/n)=I(\gamma-\beta)-\LL(\zeta_{\boldsymbol{\tau}}).
\end{equation}
This is expansion of the energy of the remaining charge. For the integral below $D$ is evaluated at the images of the variables, and $dy$ denotes product length measure. Define
\[
 \mathcal I(m;W)=\frac1{\prod_a m_a!}
 \int D\,\exp\left(\sum_a\sum_{i=1}^{m_a}W_a(y_{ai})\right)dy .
\]

\begin{lemma}\label{replace}
For some fixed neighbourhood of $\boldsymbol{\tau}_*$, uniformly in the integer sectors there,
\begin{equation}\label{Q}
 Z_{j,l}=C_n(2\pi)^{-2m_X-m_0-m_1}\mathcal I(m;nV+J/n)(1+o(1))
\end{equation}
for fixed real analytic functions $J_a$.
\end{lemma}
\begin{proof}
\emph{Weights.} In the coordinate $\widetilde{\sigma}=x-1$ put $z(\widetilde{\sigma})=\widetilde{\sigma}/(2+\widetilde{\sigma})$ and $g(\widetilde{\sigma},v)=\log((z(\widetilde{\sigma})-z(v))/(\widetilde{\sigma}-v))$ with its removable value. At a midpoint $\widetilde{\sigma}=\widetilde{\sigma}_i$,
\[
 \log|P_X'(z(\widetilde{\sigma}))|=
 \log\{\Gamma(n\widetilde{\sigma}+1/2)\Gamma(n(1-\widetilde{\sigma})+1/2)\}
 -(n-1)\log n+\sum_i g(\widetilde{\sigma},\widetilde{\sigma}_i)-g(\widetilde{\sigma},\widetilde{\sigma}).
\]
Stirling's formula on interior compacts gives $n\int\log|z(\widetilde{\sigma})-z(v)|\,dv+
\log(2\pi n/z'(\widetilde{\sigma}))$ plus a fixed analytic term divided by $n$ and $O(n^{-3})$. Here and in $\log Q_0$ we use midpoint summation on each group, whose first error for a sum is minus the endpoint derivative difference divided by 24 times the group size on rescaling to $[0,1]$. Thus the first hole weight is $(2\pi)^{-2}d_i\exp(nV_X+J_X/n+O(n^{-3}))$. On the circle apply the same summation to $\log|P_X/Q_0|^2$, using $|u-a|=|1-au|$. The weight is $(2\pi)^{-1}(2\pi/v_j)\exp(nV_a+J_a/n+O(n^{-3}))$. These expansions define $J$. The total logarithmic truncation error is $O(n^{-2})$. On the full grids the corresponding errors after the leading fields are $O(\log n)$ per point by Stirling with arguments at least one.

\emph{Meshes.} On the circle use a lifted coordinate
\[
 \varphi_n(\theta)=\{\arg B(e^{\ii\theta})-\pi/2\}/(2\pi n),\qquad
 \varphi_n'=v/(2\pi n).
\]
Its nodes are integer multiples of $1/n$ and $2\pi/v$ is the length Jacobian divided by $n$. On $X$ use $\widetilde{\sigma}$ with midpoint mesh. The phase derivatives converge analytically on a fixed strip by the displayed sum for $v$ and compactness of the zeros. Their limits are strictly positive. By shrinking the strip their real parts stay positive, so the inverses on slightly enlarged intervals are analytic on uniform complex neighbourhoods. In each mesh coordinate the equilibrium density is at most $1-\delta$ for a fixed $\delta>0$, since the limiting coordinate differential is the capacity. Move integration ends by $O(1/n)$ to mesh cell boundaries, keeping them strictly outside the bands.

\emph{Concentration.} We need the same concentration estimate at every stage of the replacement, since the order of the variables to be integrated is arbitrary. Label all variables and divide by the factorials. On the local intervals any mixture of sums and integrals has probability $O(e^{-c_3 n^2})$ outside a fixed weak neighbourhood of $\zeta_{\boldsymbol{\tau}}$ for the empirical measures divided by $n$. The same holds for the original sector on the full grids. Indeed, truncate same-component logarithms from below to obtain an upper bound, include the diagonals at cost $O(n)$ for fixed truncation and use compactness and uniqueness, then remove the truncation. For full grids split arcs can meet, so truncate also between these arcs. All remaining volume and counting factors cost $O(n\log n)$ at most. 

For the lower bound use midpoint quantiles of $\zeta_{\boldsymbol{\tau}}$ spaced by at least $1/(n(1-\delta))$ in mesh coordinates. Round discrete variables to their nearest nodes and keep continuous ones within $c_4/n$ of their quantiles. For small $c_4$ gaps are at least $c_5/n$, so the close-pair estimate of Section 2 applies. This gives the matching energy. Uniformity follows by taking convergent subsequences of masses in a smaller closed neighbourhood. Omitting one variable from the empirical measures costs $O(1/n)$ against bounded tests.

\emph{Localization.} Concentration controls the empirical distribution but still allows a single point to leave its band. To bound this event, hold the remaining points fixed and compare the weight outside the local interval with its integral or sum inside. With the other coordinates in a sufficiently small weak neighbourhood, the conditional log weight per $n$ has upper bound arbitrarily close to
\[
 \Phi_a(y)=V_a(y)+2\varepsilon_a\int\log|\psi_a(y)-w|\,d\rho_{\zeta_{\boldsymbol{\tau}}}(w).
\]
Truncation gives this uniformly, by bounded equilibrium densities. Write $\ell_a$ for its maximum. Outside the local intervals there is a fixed loss from $\ell_a$. For a lower bound $e^{n(\ell_a-\epsilon)}$ on the conditional integral, average the logarithm over a fixed interior band subinterval and use Jensen's inequality. The averaged kernel is continuous. 

For a discrete sum discard mesh nodes within $1/(3n)$ of another same-component coordinate. On a slightly smaller fixed band interval the slack and weak closeness leave at least $c_6 n$ candidates. For each other coordinate the mean truncation loss among these is $O(\delta'+n^{-1}\log n)$ for distance cutoff $\delta'$, by ordering mesh distances and summing logarithms. The truncated potential is uniformly close to its equilibrium counterpart. This proves the same lower bound for sums. Concentration and a union bound now localize all variables with relative error $O(e^{-c_7 n})$, also allowing the small changes of ends.

\emph{Replacement.} In the common mesh variable $w$ (equal to $\widetilde{\sigma}$ or $\varphi_n(\theta)$) extend the conditional weight including the Jacobian analytically, using squared distances continued as products of a function and its Schwarz reflection. For fixed small height $h>0$ on the two horizontal sides its logarithm divided by $n$ is at most
\[
 \ell_a+2\pi h(1-\delta)+O(h^2)+\epsilon .
\]
Indeed smooth real analytic terms change in real part by $O(h^2)$. After factoring out the coordinate differences the singular increase at equilibrium is bounded by
$(1-\delta)\int_{\R}\log(1+h^2/v^2)\,dv=2\pi h(1-\delta)$.
At fixed height weak closeness suffices. On the vertical sides a fixed loss persists by truncation and the endpoint gaps. Choose height first, then $\epsilon$ and weak tolerance. Integrate against $\pi\cot\pi(nw-\alpha)$, $\alpha=0$ or $1/2$. Residues give the mesh sum with weights $1/n$. Subtract the limiting constants $\mp\ii\pi$ above and below, which give the real integral by contour deformation. The remaining horizontal multipliers are $O(e^{-2\pi nh})$, the vertical ones bounded by alignment. Hence the absolute error is $O(e^{n(\ell_a-c_8)})$, exponentially small relative to the preceding lower bound. For bad remaining coordinates use their integrated contribution under each of the two mixed laws, exponentially small relative to its own normalizer. Moving these errors to the corresponding sides gives ratio $1+O(e^{-c_9 n})$ per replacement. Telescoping proves \eqref{Q}.
\end{proof}

\section{Absolute normalization at fixed fillings}\label{bg}
We use a single interaction independent of the particle counts. This lets us use a uniform expansion near one equilibrium, then determine its growing coefficients by Gaussian comparison at fixed rational proportions.

Put $m=\sum m_a$, $\lambda_a=m_a/m$ in this section only. On the three intervals let $d$ have values $(5/2,-5/2,-5/2)$, so $m(d\cdot\lambda)=n$. Translate the length coordinates to disjoint real intervals. With $\psi$ denoting their maps, the interaction of \cite[(1.3)]{BGK} for $\beta_{\rm BGK}=2$ and two-body order is
\[
 T(x,y)=2\varepsilon(x)\varepsilon(y)\log|\psi(x)-\psi(y)|-2\log|x-y|+
 d(x)V(y)+d(y)V(x).
\]
The logarithmic difference on a single component extends analytically with diagonal value zero by unit speed. Continue the real coordinate functions separately in the squared distances. On different components distances stay positive. With the full half-sum over ordered pairs, including the diagonal, this represents precisely the labelled integral. On probabilities $\mu$ the limiting log functional is
$-I(\rho_\mu)+(\int d\,d\mu)(\int V\,d\mu)$.

\subsection{Stability and the hypotheses of BGK}\label{stab}
We first stabilize the equilibrium against variations that change the fillings. The added interaction will have a known constant value in each sector. For a signed variation $\omega$ of total mass zero, let $\rho=\rho_\omega$ and $b_a$ be the component masses of $\omega$. Even if $\rho$ is not neutral,
\[
 I(\rho)= I_{\rm Green}(\rho_X)+
 \sum_{j\ge1}\frac1j\left|\int z^j\,d\rho(z)\right|^2 .
\]
This follows by splitting off the disk Green function and using Abel limits for the boundary logarithm (the regularized kernel is bounded below and bounded above by the singular kernel plus a constant). For finite energies, equality to zero forces zero interior charge and then a uniform boundary charge, necessarily zero because open gaps are omitted. Also $|\int V\,d\omega|\le C_V\sqrt{I(\rho)}$. For the interior test use a smooth cutoff inside the disk and Dirichlet duality. Extend the boundary test $\varepsilon V$ smoothly around the circle, correcting its mean in a gap. Its harmonic extension integrated against $\rho$ is controlled by the series and Cauchy--Schwarz since $\sum |j||\widehat V_j|^2$ for the extended test is finite. Subtract its interior integral using the cutoff again.

Add to the functional $-C_0|\lambda-\lambda_*|^2+b_*\cdot(\lambda-\lambda_*)$ at the central proportions, realized by a componentwise constant symmetric kernel. For large $C_0$ the negative quadratic variation is at least
\[
 I(\rho)-(d\cdot b)\int V\,d\omega+C_0|b|^2
 \ \ge\ I(\rho)/2+|b|^2 .
\]
Choose $b_*$ to equalize the three first variation levels. The derivative of the factor $\int d\,d\mu$ contributes only componentwise constants. Proposition~\ref{geo} gives the strict exterior inequalities and six regular soft edges. Thus the reference probability is the unique unrestricted maximum. The sets are compact, the interaction analytic and the added term is constant at fixed fillings. We remove it exactly.

\paragraph{Hypotheses used.}
All references to BGK below use \cite{BGK}, arXiv:1312.6664v2. We apply their results to the stabilized interaction. Here is the correspondence.
\begin{enumerate}
\item \emph{Hypothesis 2.1 (p.~9).} The three real intervals are compact, so confinement at infinity is vacuous. The continued kernel at the start of Section~\ref{bg} is continuous. The counts in Section~\ref{quad} are integers adding to $m$. Along any converging sequence of proportions they give the required filling fractions. The strict quadratic estimate above and the equalized levels give the unique unrestricted equilibrium and strict concavity on every fixed-filling slice.
\item \emph{Hypothesis 3.1 (p.~13).} After equalization the effective potential, measured from its common maximum, is strictly negative off the supports. These strict gaps are those proved in Proposition~\ref{geo}, restricted to the three local intervals.
\item \emph{Hypothesis 3.2 (p.~14).} For the two-body interaction, the quadratic form in BGK (3.1) is twice the stabilized negative quadratic variation estimated above. This covers every zero-total-mass direction, including transfers between components. Infinite Coulomb energy cannot be cancelled by the bounded analytic part.
\item \emph{Hypothesis 5.1 (p.~23).} The diagonal cancellation and the analytic continuations on each pair of intervals were checked at the start of Section~\ref{bg}. The stabilizer is constant on each such product.
\item \emph{Off-criticality.} Proposition~\ref{geo} gives one interior band on each interval with two soft edges and a strictly positive analytic density factor. Translation and normalization by total mass preserve these properties.
\end{enumerate}

By \cite[Lemma 7.3, Proposition 7.4 and Corollary 7.5]{BGK} the nearby fixed-filling equilibria remain regular and depend smoothly on the proportions. In particular the contour transforms vary smoothly. To see the local density control, on each interval absorb the analytic interaction into the effective external field by contour integration. The stationary square identity of Section~\ref{geometry} with polynomial $1$ expresses the squared shifted Cauchy transform as an analytic divided-difference integral plus the squared field derivative. Its two simple zeros move smoothly, and division by the two linear factors leaves a nonvanishing analytic factor locally around the band. Thus the densities vary continuously up to their moving ends, retaining capacity slack. Strict gaps persist away from the bands by continuity and at the ends by the soft-edge sign. This justifies \eqref{value} and the stability used in Lemma~\ref{replace}. The local equilibrium also solves the full sector problem by the levels and positivity of energy on neutral differences.

\subsection{Fixed-filling expansion and normalization}
By \cite[Lemma 7.1 and Corollary 7.2, p.~37]{BGK} at truncation order zero, after dividing by $\prod m_a!$ and using Stirling, on a smaller closed neighbourhood we have uniformly
\[
 \log\mathcal I(m;nV)=n^2\LL(\zeta_{\boldsymbol{\tau}})+m g(\lambda)+\gamma_{\log}\log m+
 D_0(\lambda)+o(1).
\]
The leading term follows also from the concentration argument. The labelled $m\log m$ cancels, with the entropy of the factorials included in $g$. The coefficients are smooth. We allow the real parameter $n=m(d\cdot\lambda)$ here. We identify $g,\gamma_{\log}$ at each rational $\lambda$ by taking multiples of its denominator.

\paragraph{Interpolation.}
Transport three independent Gaussian ensembles with potentials $m_a y^2/2$ by increasing quantile maps from the normalized semicircle to each normalized equilibrium component. The maps and inverses are analytic across the ends: cumulative masses there are distance to power $3/2$ times positive analytic factors. Restrict to matching slightly enlarged intervals. The cost in log normalization is exponentially small at fixed proportions by the strict gaps and one-point localization, using Gaussian tails for the unbounded reference. Let $y(x)$ be the inverse map and $\mu=\zeta_{\boldsymbol{\tau}} n/m$. For the target and transported log densities $H_1,H_0$ we have exactly
\[
 H_1-H_0=\sum_{i,j}R(x_i,x_j).
\]
On a component the kernel starts with $\log(|\psi(x)-\psi(x')|/|y(x)-y(x')|)$, whose diagonal $-\log y'(x)$ subtracts the transport Jacobian. Between components use $\varepsilon_a\varepsilon_b\log|\psi(x)-\psi(x')|$. Add half the sum at the two arguments of $(d\cdot\lambda)V(x)+\lambda_a y(x)^2/2$. This gives an analytic kernel. Subtraction of the two equilibrium equations makes $R\mu$ constant on each band, hence on its interval by analyticity. With $\Xi=\sum\delta_{x_i}-m\mu$, its mass zero on each component gives
\[
 H_1-H_0=m^2 R[\mu,\mu]+R[\Xi,\Xi].
\]
Convexity of the log integral along the linear interpolation bounds the log ratio minus the first term between the two endpoint expectations of $R[\Xi,\Xi]$.

Explicitly let $W_1$ be the mean empirical resolvent (unscaled sum), $W_2$ its connected covariance and $G_\mu$ the probability transform. Each expectation is
\[
 \frac1{(2\pi\ii)^2}\oint\!\oint R(z,w)
 \big\{W_2(z,w)+(W_1-mG_\mu)(z)(W_1-mG_\mu)(w)\big\}\,dz\,dw .
\]
Use nested contours around the separated intervals. In \cite[Lemma 6.3, p.~34]{BGK} the leading orders for one and two resolvents are $m$ and $1$, respectively. In particular $W_1-mG_\mu=O(1)$ and $W_2=O(1)$ on the contours for the fixed rational proportions used here. One can recenter the component constants at the chosen proportions without changing the conditional law. For the Gaussian endpoint apply that lemma before transport with the composed analytic kernel and use independence between components. The covariance includes the diagonal. Estimating the diagonal separately would lose an order. No intermediate interaction requires an expansion.

The Gaussian integral divided by $r!$ for $r$ variables is $(2\pi)^{r/2}r^{-r^2/2}\prod_{j=1}^{r-1}j!$ by Hermite norms. Euler--Maclaurin gives logarithm $-3r^2/4+r\log(2\pi)-(\log r)/12+O(1)$. The bounded comparison after subtraction of a quadratic term forces $g=\log(2\pi)$ and $\gamma_{\log}=-1/4$ on rational proportions, hence throughout by continuity. Finally the bounded perturbation $\sum J_a/n$ contributes $\sum\int J_a\,d\zeta_{\boldsymbol{\tau},a}+o(1)$ by concentration uniformly. Together with \eqref{Q}, the power of $2\pi$ is $m-2m_X-m_0-m_1=-m_X$.

\section{Curvature and the sector sum}
We need only rough analytic bounds on the curvatures. The slope of the preferred filling follows from the signs of an infinitesimal equilibrium charge.

The Hessian of $\F$ is positive definite locally. After subtraction of its tangent, the level inequalities bound the remainder below by the energy of the neutral charge difference. The linear term is indeed the derivative by scaling each hole component, feasible locally by slack. Smooth tests equal to one on one local interval and zero on the others give a lower bound $c_1((\Delta Q)^2+(\Delta h)^2)$ by Dirichlet duality. The equality of circle levels at the reference point gives $\F_h=0$. The implicit function theorem and uniqueness therefore yield
\begin{equation}\label{exp}
 \F(q+u,h_*+v)=F(q)+Su+a u^2+c(v-pu)^2+O((|u|+|v|)^3).
\end{equation}

\subsection{The inverse capacitance matrix}
Here the physical charge is the remaining signed measure $\sigma-\eta$. Work in disk coordinates to keep all conductors compact. Write $E_X,E_0,E_1$ for the three closed bands at the reference masses. For net charges $(u,v,-u-v)$ let $\mathcal E(u,v)$ be the minimum of $I$ among signed finite-energy measures on their union with these component masses. No sign constraint is imposed on a floating conductor. We use $-\Delta U=2\pi\rho$ and $I=\int U\,d\rho$, with no factor of $1/2$. The reduced capacitance matrix sends the potential differences relative to $E_1$ to the first two charges.

\begin{proposition}\label{elastance}
For all real $u,v$,
\begin{equation}\label{cap}
 \mathcal E(u,v)=\tfrac12 (u,v)\nabla^2\F(q,h_*)(u,v)^{\mathsf T}
 =a u^2+c(v-pu)^2.
\end{equation}
In particular the inverse reduced capacitance matrix is
\[
 \mathsf P=\begin{pmatrix}a+cp^2&-cp\\-cp&c\end{pmatrix}.
\]
Thus $c=\mathcal E(0,1)$ and $a=\min_v\mathcal E(1,v)$, attained at $v=p$.
\end{proposition}
\begin{proof}
Set $(Q,h)=(q,h_*)+\epsilon(u,v)$. The hole masses vary at rates $(-u,v,-u-v)$, so the remaining signed charge varies at rates $(u,v,-u-v)$. Denote its derivative by $\omega_{u,v}$. The square-root description in Section~\ref{bg} gives differentiability in $L^r$ for $1<r<2$. Indeed differentiation of a translated positive-part square root gives a locally $L^r$ inverse root, continuous under translation in these spaces. The endpoints stay separated. There is no boundary atom, and the derivative is supported on the original bands. Potentials differentiate uniformly by H\"older's inequality and the uniform local integrability of every finite power of the logarithm on these smooth arcs.

Write $L_X,L_0,L_1$ for the levels of the remaining potential on the moving bands. At each fixed interior point the level equation holds for all sufficiently small perturbations. Thus $U^{\omega_{u,v}}$ is constant with values $\dot L_i$ on the three original bands, including endpoints by continuity. Every competitor differs by a charge $\chi$ of mass zero on each band. Consequently $I(\omega_{u,v}+\chi)=I(\omega_{u,v})+I(\chi)$, proving unique minimality. This argument accounts for endpoint motion without differentiating the charge twice.

At every nearby point the directional derivative of $\F$ equals $2[u(L_X-L_1)+v(L_0-L_1)]$ by the level equations. Differentiating the levels once yields twice $I(\omega_{u,v})$. This proves \eqref{cap} by \eqref{exp}. Polarization, or integration of the potential against a second loading, gives $(\dot L_X-\dot L_1,\dot L_0-\dot L_1)^{\mathsf T}=\mathsf P(u,v)^{\mathsf T}$. Positive definiteness makes this map invertible. In particular $\mathsf P_{22}=c$, $p=-\mathsf P_{12}/\mathsf P_{22}$ and $a=\det\mathsf P/\mathsf P_{22}$.
\end{proof}

The same proof works for any finite number of separated bands whenever the fixed-mass equilibrium has differentiable densities in the above sense, constant levels and a fixed background. In independent charge coordinates the half-Hessian is the inverse reduced capacitance matrix. For a linear loading map $D$ into those coordinates it is the pullback $D^{\mathsf T}\mathsf P D$. This identity alone supplies neither the sector expansion nor the arithmetic phase.

\begin{remark}
For a grounded imaginary axis the Green kernel on a positive interval is $\log((x+y)/|x-y|)$. Thus its minimum energy for unit mass is the inverse capacitance relative to ground in our convention. If instead one integrates over the charge and its reflected negative image in the full plane, the result is twice this energy. Equivalently, grounding by balayage gives exactly the single Green energy in \eqref{bal}.
\end{remark}

\begin{lemma}\label{bounds}
We have $-1<p<0$, $a\ge\log 8$ and $0<c<13$.
\end{lemma}
\begin{proof}
Take $\omega=\omega_{1,p}$. Its potential equals $\dot L_X$ on the interval and $\dot L_Y$ on both arcs since the second potential difference vanishes. Hence $\dot L_X-\dot L_Y=I(\omega)=a>0$.

The complement on the sphere is connected. The potential, harmonic there including infinity in disk coordinates, lies strictly between the two levels. At interior arc points the inward derivatives into the complement on both sides are positive by the boundary point lemma, and on the interval both are negative. The jump formula for $-\Delta U^\omega=2\pi\omega$ therefore gives strictly negative charge on each arc and positive charge on the interval. There are no endpoint atoms. This proves the slope bounds. By \eqref{bal} the energy is at least the Green energy of the interval probability, bounded below by $\log2+\log4$ since $x+y\ge2$ and the minimum logarithmic energy on $[1,2]$ is $\log4$ (the arcsine law).

For $c$ use \eqref{cap} with the difference of two arc probabilities as a trial charge. Use the arcsine probabilities on $|t|\le1/2000$ and $|v|=|1/t|\le1/40$, by approximation in energy by bounded smooth densities inside the bands (truncate, normalize and mollify). The origin in the second chart is regular. In the neutral energy the logarithms of $|v|$ cancel, leaving two self energies and the cross term $2\iint\log|1-tv|$. Consequently
\[
 c\le\log4000+\log80+2\log(1+1/80000)<13 .
\]
\end{proof}

\subsection{A comparison with two arcs alone}
Removing the floating conductor gives a useful explicit upper bound. In the coordinate $t$ let $k_0=b_0/b_1$, $k'_0=\sqrt{1-k_0^2}$, and $K(k)=\int_0^{\pi/2}(1-k^2\sin^2 t)^{-1/2}\,dt$.
\begin{proposition}\label{ell}
For the two arcs alone the inverse capacitance is
\[
 c_{\rm arcs}=\frac{\pi}{2}\frac{K(k'_0)}{K(k_0)},\qquad c<c_{\rm arcs}.
\]
\end{proposition}
\begin{proof}
Rotate the axis to the real line. Give the inner interval positive density and the outer rays negative density of absolute value
\[
 \frac{\delta_{\rm arc}}{\pi\sqrt{|(t^2-b_0^2)(t^2-b_1^2)|}},\qquad
 \delta_{\rm arc}=\frac{\pi b_1}{2K(k_0)}.
\]
Substitution $t=b_0\sin\theta$ on the inner half and $t=b_1/\sin\theta$ on the outer half gives masses $1,-1$. The Cauchy transform in the upper half-plane is
\[
 \frac{\ii \delta_{\rm arc}}{\sqrt{z^2-b_0^2}\sqrt{z^2-b_1^2}},
\]
each root asymptotic to $z$. Indeed reflection gives the lower branch and the jump is $-2\pi\ii$ times the stated signed density. Cauchy integration applies since the endpoint singularities are inverse roots and the branches decay quadratically. The transform is purely imaginary on the conductors, so the logarithmic potential is constant on each, with equal outer levels by symmetry. This proves minimality by the same zero-mass comparison. The drop across the gap is
\[
 \delta_{\rm arc}\int_{b_0}^{b_1}\frac{dt}{\sqrt{(t^2-b_0^2)(b_1^2-t^2)}}=
 \frac{\delta_{\rm arc}}{b_1}K(k'_0)
\]
by $t^2=b_1^2-(b_1^2-b_0^2)\sin^2\theta$. The potential on the original positive real axis has derivative $-x\int(x^2+t^2)^{-1}\,d\rho(t)<0$ for this signed loading $\rho$, since all positive mass lies closer to zero than all negative mass. It cannot be constant on $E_X$. Thus the trial charge with no charge on $E_X$ cannot minimize the three-conductor problem.
\end{proof}

With the convention $\exp(\pi\ii\tau j^2)$ the filling parameter is $\tau_{\rm fill}=\ii c_h/\pi$. For the two arcs alone the bare Gaussian sum has $\tau=\ii c_{\rm arcs}/\pi$. The Fourier series after Poisson summation instead uses $\ii\pi/c_{\rm arcs}$. Neither parameter determines $h_*$.

\subsection{Summing sectors}
\noindent
Put $L_n=2\pi e^{-nS}$, $d=j-nq$, $e=l-nh_*$. Equations \eqref{value}, \eqref{Q} and \eqref{exp} give for bounded $d,e$
\[
 Z_{j,l}=K_n L_n^d\exp\{-a d^2-c(e-pd)^2\}(1+o(1)).
\]
Here $K_n$ is the common value obtained by evaluating smooth factors at $\boldsymbol{\tau}_*$, including $C_n\exp(n^2(I(\gamma-\beta)-F(q)))(2\pi)^{-n(1-q)}$ and the central power $m^{-1/4}$. For bounded $d$ the normalized summands in the neighbourhood are bounded by $C e^{-c_2 e^2}$ by strict curvature and the uniform expansion. Outside, compactness and uniqueness in Section 2 give an exponential loss at speed $n^2$ relative to a central sector. Indeed its selected measures can be approximated by rounding separately in each component with prescribed counts. The separating endpoints have zero limiting mass. Thus for each fixed real $b$, completing the square gives
\begin{equation}\label{H}
 \sum_l e^{bl}Z_{j,l}=
 K_n e^{bnh_*+b^2/(4c)}(L_n e^{bp})^d
 e^{-a d^2}\theta_c(nh_*+pd+b/(2c))(1+o(1)).
\end{equation}
The Gaussian bound absorbs the tilt and the outer loss absorbs $e^{O(n)}$. Uniformity in unbounded $b$ is unnecessary.

\section{Selecting one eigenvalue at every phase}\label{root}
A tilt changes the argument of the theta function continuously. At the matrix level it changes only column weights, so the same gap estimate holds for every tilt.

\begin{lemma}\label{ratios}
For every real $u$ put $\mathfrak{b}_j(u)=e^{-a(j+1/2)^2}\theta_c(u+p(j+1/2))$ and $R_j=\mathfrak{b}_j/\mathfrak{b}_{j-1}$. Then $R_{j+1}/R_j\le 1/25$ for all integers $j$.
\end{lemma}
\begin{proof}
Let $N_0$ count all inner circle nodes. By \eqref{CB} the left side of \eqref{H} is $e^{bN_0}e_j(A_bA_b^*)$, where inner columns of $A$ are multiplied by $e^{-b/2}$. Use the Cayley map with scale $\sqrt2$ instead of one. The matrix is still diagonally weighted Cauchy by the fractional linear difference identity. Thus $Z A_b-A_b U$ has rank one, with $U$ diagonal unitary and $\|Z\|\le(\sqrt2-1)/(\sqrt2+1)$. By rank-one singular value interlacing the positive eigenvalues of $A_bA_b^*$ satisfy $\lambda_{i+1}\le\rho\lambda_i$, $\rho=0.03$. In fact the squared norm bound is less than $\rho$.

Each index set $i_1<\cdots<i_j$ contributes at most $\rho^{\sum(i_l-l)}$ times the leading product. The differences are a partition in reverse order, so
\[
 1\le\frac{e_j}{\prod_{i\le j}\lambda_i}\le
 \prod_{l\ge1}(1-\rho^l)^{-1}\le e^{\rho/(1-\rho)^2}<1.04 .
\]
Hence $e_{j-1}e_{j+1}/e_j^2\le\rho(1.04)^2<1/25$. Take any subsequence of $n=10l+5$ along which $nh_*$ tends modulo one to $u_0$. Apply this inequality at index $(n+1)/2+j$. Given any desired $u$, first fix $b=2c(u-u_0)$ and then pass to the limit in \eqref{H}. All geometric factors cancel. This proves the lemma even if the untilted phases form only a finite orbit.
\end{proof}

For $T_u(w)=\sum_{j\in\Z}(-w)^j\mathfrak{b}_j(u)$ define
\[
 r_i^*(u)=(R_i R_{i+1})^{-1/2}.
\]
On $|w|=r_i^*$ the term of index $i$ dominates, since at offset $\pm l$ the relative modulus is at most $5^{-l^2}$ and $2\sum_{l\ge1}5^{-l^2}<1$. The winding is $i$. Between $r_{-1}^*$ and $r_0^*$ there is precisely one simple zero, positive by the opposite signs at the positive endpoints. Write it $e^{-f(u)}$. Simplicity and the continuous boundaries give continuity and periodicity. Since $\mathfrak{b}_j(-u)=\mathfrak{b}_{-1-j}(u)$ the annuli are reciprocal and $f$ is odd.

For $k=(n+1)/2+s$ let $d_k=k-nq$ and $u_n=nh_*+ps$. Consider
\[
 \frac{\det(1-w e^{2as}M/L_n)}
 {(-w)^k(e^{2as}/L_n)^k K_n L_n^{d_k}
 \exp(-a s^2-a s)} .
\]
At each fixed Laurent index $j$ its coefficient of $(-w)^j$ is $\mathfrak{b}_j(u_n)+o(1)$ by \eqref{H} at $b=0$. The finite coefficient ratios obey the same gap bound as in Lemma~\ref{ratios}. Since the central coefficient and its two neighbours stay bounded above and away from zero for bounded $s$, iteration bounds the absolute coefficients by $C^{1+|j|}25^{-|j|(|j|-1)/2}$. This gives uniform convergence to the moving series on compact annuli. The two radii stay in such an annulus with a uniform margin of dominance. The determinant thus has $k-1$ and $k$ zeros inside the two circles. Its intervening zero is $L_n e^{-2as}/\lambda_k$, and differs from $e^{-f(u_n)}$ by $o(1)$ by compactness and uniqueness. This proves \eqref{result}.

\section{Strict oscillation}
We show that the root lies strictly to one side of one throughout a half-period. This avoids any arithmetic assumption on the filling.

First, $\max\theta_c/\min\theta_c<32$. For $3\le c<13$ the maximum at zero by Poisson summation is at most $1+2\sum_{m\ge1}e^{-3m^2}<1.11$, and a nearest term gives the lower bound $e^{-13/4}$. For $c<3$ the Fourier coefficients relative to the constant are $v^{m^2}$ with $v=e^{-\pi^2/c}<0.038$, giving the claim directly. Thus $\mathfrak{b}_1/\mathfrak{b}_{-1}$ and $\mathfrak{b}_{-2}/\mathfrak{b}_0$ are at most $32e^{-2a}<1$, placing one strictly inside the selected annulus.

Pairing indices $j$ and $-1-j$ and using the same Fourier series gives
\[
 T_u(1)=-4\sqrt{\pi/c}\sum_{m\ge1,\,j\ge0}
 v^{m^2}(-1)^j e^{-a(j+1/2)^2}
 \sin(2\pi m u)\sin(\pi m(2j+1)p).
\]
The first term including the initial minus sign is strictly positive for $0<u<1/2$ by Lemma~\ref{bounds}. Since $|\sin(kx)|\le k|\sin x|$ for positive integers and $v<0.47$, the remaining absolute sum relative to that term is at most
\[
 \left(\sum_{m\ge1}m^2\,0.47^{m^2-1}\right)
 \left(\sum_{j\ge0}(2j+1)8^{-j(j+1)}\right)-1
 <1.46\cdot1.05-1<1 .
\]
For the first sum retain $m=1,2,3$ and bound subsequent ratios by $0.01$, and for the second retain $j=0,1$ with subsequent ratios below $0.001$. Thus $T_u(1)>0$. Its sign at $r_{-1}^*$ is negative, so $f(u)>0$.

For $n=10l+5$ the phases are $5h_*+10lh_*$. If $10h_*$ is rational the finite orbit is invariant under negation and contains $5h_*\in(0,1/2)$ and its negative. Otherwise the orbit is equidistributed by summing geometric progressions for each nonzero Fourier mode. In either case there are limit points of both signs for $f$, whose average is zero by oddness. Taking logarithms of the normalized eigenvalues proves the geometric mean claim and completes Theorem~\ref{main}.

\section{Numerical check}
The table compares the observed log correction $\log\lambda_k+nS-\log(2\pi)$ with the selected root for $k=(n+1)/2$. We used $S=2.55767071$ and the discrete equilibrium with 1024 interval cells and 2048 circle cells for the phase and curvature parameters. The constants were obtained independently of the spectrum. The sign at $85$ differs, illustrating the risk of reading a small finite correction as a limiting sign. Differences are computed before rounding. The final bisection half-width is below $4\cdot10^{-9}$ in log units, excluding arithmetic and equilibrium errors. The script \texttt{anc/table34.py} reproduces the table. No error rate is inferred.
\begin{center}
\begin{tabular}{rrrr}\toprule
$n$&Observed&$f(nh_*)$&Difference\\\midrule
35&0.174634&0.222140&$-0.047506$\\
85&$-0.014843$&0.015078&$-0.029921$\\
125&0.050799&0.054681&$-0.003882$\\
145&$-0.419512$&$-0.406345$&$-0.013167$\\
185&0.355934&0.368985&$-0.013050$\\
235&$-0.404171$&$-0.393668$&$-0.010503$\\
275&0.402509&0.409662&$-0.007153$\\
315&$-0.416533$&$-0.409464$&$-0.007069$\\
\bottomrule
\end{tabular}
\end{center}

As a separate check, \texttt{anc/capacitance34.py} uses Chebyshev expansions of charges relative to arcsine measures. It reproduces Proposition~\ref{ell} for three test geometries. On treating the rounded extreme free grid centres $1.0913,1.9507,0.1806,3.9032$ as exact endpoints, it gives $c_{\rm arcs}\simeq4.45903$ and $c\simeq4.42292$. The discrete Hessian on the original grid gives $4.41839$. The two geometries differ at the mesh scale. These values do not certify continuum endpoints or curvature bounds.

\appendix
\section{Rational bounds for the geometry}\label{cert}
The auxiliary file \texttt{anc/certify34.py} verifies three finite inequalities by integer arithmetic. We specify the bounds to make them reproducible without numerical optimization.

For the first integral in Section~\ref{geometry} use 95 cells of width $1/100$, the two logarithms at left ends and the subtracted rational function at right ends. The upper sum is below $0.11$. For the integral of the positive part in the estimate preceding \eqref{ineq}, use 512 cells on $[1,2]$. Bound $g(x)-g_0$ by $w\log(1.5/x)$ at left ends with $w=1$ on the left half and $0.6$ on the right half, and the increasing log odds at right ends. On the last cell replace $2-x$ by the cell width and add $0.07/512$ to the integral, since $\int_0^1-\log t\,dt=1$. The resulting bound is below $0.056$. Finally partition $[1.5,10]$ into cells of width $0.01$, evaluating the positive inverse hyperbolic sine at right ends and the four subtracted ones at left ends. The maximum upper bound including $0.0175+0.056$ is below $-0.005$. After reduction to $1\le x\le2$, twice the first 22 terms of the inverse hyperbolic tangent series at $(x-1)/(x+1)$ have error at most $3/3^{45}$. The code uses outward rounding at scale $10^{18}$ and integer square roots.

\section*{Status and use of generative AI}
ChatGPT assisted in developing and drafting the arguments and computations. Claude suggested the capacitance interpretation and assisted with checks of intermediate working notes and numerical comparisons. This preprint presents a working proof. It has not been peer reviewed or formally verified. Section~\ref{stab} lists the assumptions used from BGK and their verification in this model.


\begin{thebibliography}{9}
\bibitem{BT} B. Beckermann and A. Townsend, On the singular values of matrices with displacement structure, \href{https://arxiv.org/abs/1609.09494v1}{arXiv:1609.09494v1}, numbering as in this version.
\bibitem{BG} G. Borot and A. Guionnet, Asymptotic expansion of $\beta$ matrix models in the multi-cut regime, \emph{Forum Math. Sigma} \textbf{12} (2024), \href{https://arxiv.org/abs/1303.1045}{arXiv:1303.1045}.
\bibitem{BGK} G. Borot, A. Guionnet and K. K. Kozlowski, Large-$N$ asymptotic expansion for mean field models with Coulomb gas interaction, \href{https://arxiv.org/abs/1312.6664v2}{arXiv:1312.6664v2}.
\bibitem{C} S. Zhanakhmetov, The central eigenvalues of weighted Cauchy matrices with one free interval, \href{https://hexagonmath.org/2612.09815v1}{Hexagon 2612.09815v1}.
\bibitem{Clark} D. N. Clark, One dimensional perturbations of restricted shifts, \emph{J. Analyse Math.} \textbf{25} (1972), 169--191.
\bibitem{Fourier} S. Zhanakhmetov, Eigenvalue asymptotics for Fourier sampling on uniform and nonuniform grids, \href{https://hexagonmath.org/2612.10304v1}{Hexagon 2612.10304v1}.
\end{thebibliography}
\end{document}